\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,booktabs}
\usepackage{enumitem,needspace,tikz}
\usepackage[labelsep=period]{caption}
\usepackage{hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={A four-fifths lower bound for deterministic queries to monotone graph properties},
  pdfauthor={},pdfsubject={The Aanderaa--Karp--Rosenberg evasiveness conjecture},
  pdfkeywords={decision trees, monotone graph properties, graph evasiveness, Smith theory, simplicial homology}}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\keepresult}[1]{\AddToHook{env/#1/before}{\Needspace{5\baselineskip}}}
\keepresult{theorem}\keepresult{lemma}\keepresult{proposition}\keepresult{corollary}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\DeclareMathOperator{\Sym}{Sym}
\definecolor{warm}{RGB}{147,62,20}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\eps}{\varepsilon}
\title{A four-fifths lower bound for deterministic queries to monotone graph properties}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE A four-fifths lower bound for deterministic queries\\[2pt]
to monotone graph properties\par}
\medskip
\csname @author\endcsname
\end{center}

\begin{abstract}
Every deterministic decision tree for a nonconstant monotone graph property on $n$ vertices
must query at least $(4/5-o(1))\binom{n}{2}$ pairs on some input. The error is uniform
over all such properties. Recent four-block arguments of Mart\'in Salvador and
of Wu and Peng give $(3/4-o(1))\binom{n}{2}$. We use five equal independent sets and a smaller remainder.
After fixing all pairs incident to the remainder, we test acyclicity on the ten cuts
between equal sets. A computer-assisted proof uses signed sums of simplex boundaries
and a finite search on 544 graph classes. A second argument removes clique edges in
two steps and packs two graphs with disjoint edge sets. This couples the finite test
for a property to the test for its dual at a possibly different block size. A theorem of Green
and Tao supplies compatible primes for every sufficiently large graph order.
\end{abstract}

\section{Introduction}

How many pairs must an algorithm inspect to decide a graph property?
The input is a simple undirected graph on a known set of $n$ vertices.
Each query asks whether one unordered pair of distinct vertices is an edge.
A deterministic decision tree chooses its next pair using the preceding answers.
Write $D(f)$ for the minimum worst-case number of queries needed to compute $f$ exactly.
Computation between queries is unrestricted.

A graph property is a Boolean function invariant under every permutation of the
vertices. It is increasing if adding edges preserves acceptance, and decreasing
if deleting edges does so. We call either kind monotone. A property is
\emph{evasive} if $D(f)=\binom n2$. The Aanderaa--Karp--Rosenberg conjecture
asserts evasiveness for every nonconstant monotone graph property.
For the original recognition problem see
Rosenberg \cite{rosenberg}. Best, van Emde Boas and Lenstra
\cite[\S 1]{best} give an early explicit formulation of the full-depth conjecture.

\begin{theorem}\label{thm:main}
For every $\eps>0$ there is an $n_0$ such that for every $n\ge n_0$ and every
nonconstant monotone graph property $f$ on $n$ vertices,
\[
                 D(f)\ \ge\ (4/5-\eps)\binom n2 .
\]
\end{theorem}

The proof is computer-assisted. Its only exhaustive search concerns graphs on
six labels, one distinguished. The size of this calculation is independent of
$n$. Full evasiveness for arbitrary orders remains open.

\subsection{Earlier bounds and methods}

Two features of the conjecture are important here. The number of vertices can be
arbitrary, and the property can change with that number. Table~\ref{tab:previous}
compares lower bounds with both quantifiers.
\begin{table}[ht]
\centering
\caption{General bounds, expressed as $D(f)\ge(c-o(1))n^2$.}\label{tab:previous}
\smallskip
\begin{tabular}{@{}lc@{}}
\toprule
Source & $c$\\
\midrule
Rivest and Vuillemin \cite[Theorem 4.8]{rv} & $1/16$\\
Kleitman and Kwiatkowski \cite{kk} & $1/9$\\
Kahn, Saks and Sturtevant \cite[Theorem 6]{kss} & $1/4$\\
Korneffel and Triesch \cite{kt} & $8/25$\\
Scheidweiler and Triesch \cite{st} & $1/3$\\
Mart\'in Salvador \cite{salvador} and Wu and Peng \cite[Theorem 1]{wp3} & $3/8$\\
Theorem~\ref{thm:main} & $2/5$\\
\bottomrule
\end{tabular}
\end{table}

For special orders, much stronger results were known early.
Kleitman and Kwiatkowski \cite[Theorem 1(d)]{kk} already obtained $2n^2/5$ for
powers of five. Kahn, Saks and Sturtevant \cite[Theorem 1]{kss} proved full
evasiveness for every prime-power order. Their method associates an acyclic
complex to a decision tree of depth smaller than the number of variables.
Symmetries then give constraints on a much smaller family of graphs.

For $n=5q$ with $q$ a prime power, Naik \cite[\S\S 5.3--5.5]{naik}
gives the $10q^2$ count under extra conditions on a restriction with five
clique interiors. Dugongue \cite[\S 1]{dugongue} proves it for every
nonconstant monotone property at these orders, by varying the interiors.
The issue for general orders is what to do with the remaining vertices.

Earlier arguments using block graphs or combining different symmetries include
the calculation for powers of eleven in \cite[pp.~89--91]{kk}, the six-vertex case
in \cite[\S 4]{kss} and the restrictions in Korneffel's thesis
\cite[proof of Theorem 2.9]{thesis}. Wu and Peng \cite[Theorems 3 and 4]{wp}
use equal blocks, affine actions with an exterior permutation, and homology tests
that go beyond Euler characteristic in their work on composite orders.

Two recent manuscripts obtain the coefficient $3/8$ with four equal blocks.
Mart\'in Salvador \cite[\S\S 2--4]{salvador} sets aside a singleton and a
remainder and uses matrices describing how a relabeling moves vertices
between blocks. Wu and Peng \cite[Theorem 1]{wp3} give $6q^2+q-1$ queries
for $n\ge8$ and $q$ the largest prime power at most $n/4$. They use four equal blocks, exchange the remaining
vertices with part of a block and check alternating sums on thirteen restrictions.
Our proof uses the same exchange on five blocks. To exploit the extra block,
we use signed sums of cycles and a separate argument that relates two sizes
of complete bipartite graphs. The improvement concerns the leading constant.
The proof uses neither four-block bound. Its error term is $o(n^2)$,
whereas \cite{wp3} gives an explicit power saving at coefficient $3/8$.

\subsection{How the two restrictions fit together}

We describe the proof for an increasing property. Complementing the output
handles a decreasing one. We can first reduce to $m=n-o(n)$ vertices and a
property $g$ that rejects graphs with an isolated vertex and accepts graphs
with a universal vertex, unless the prime-power theorem already suffices.
Write
\[
 u_s=g(K_{s,m-s}),\qquad v_s=g(K_s\sqcup K_{m-s}).
\]
Here $K_{s,t}$ is complete bipartite, $K_s$ is complete and $\sqcup$ denotes
disjoint union. The two displayed graphs are complements.

Take a prime $q$ just below $m/5$. Five blocks of size $q$ have
$\binom52 q^2=10q^2$ pairs between them, close to $2m^2/5$. We will prove that
depth below $10q^2$ forces $u_q=0$. Applying the same argument to the dual
at a possibly different prime $q'$ forces $v_{q'}=1$. The two conclusions alone are
consistent with monotonicity. Two large disjoint cliques and a complete
bipartite graph are generally incomparable under inclusion.

\Needspace{6\baselineskip}
The link comes from a block of about $3m/5$ vertices. Leaving all pairs
that meet it free gives about $21m^2/50$ variables, slightly more than $2m^2/5$.
At smaller depth one can erase its internal edges in certain graphs.
Two erasures let us pack a graph of value $v_{q'}$ into the complement of
a graph tested by the dual. This gives $v_{q'}\le u_q$. The sizes must fit
exactly. Allowing one shared vertex in the packing makes this possible at
both parities of $m$.

For example, at $m=96$ take $q=17$ and $q'=19$. The remainders after
five blocks are $11$ and $1$, respectively. The packing uses a clique of
size $17$ and one of size $19$ sharing a vertex. This leaves
$96-(17+19-1)=61$ vertices, a prime number, for the large block.

\paragraph{Contribution and provenance.}
Radu Curticapean directed the investigation of deterministic graph evasiveness.
AI systems developed the proofs, investigated prior work, wrote the manuscript
and carried out the computations. No claim of authorship or priority is made.

\section{From a shallow decision tree to an acyclic complex}\label{sec:orbit}

We will fix some pairs and apply symmetries to the remaining ones. This
section records the two consequences that we need from the fixed-point
method of Kahn, Saks and Sturtevant \cite{kss}. One is an alternating sum.
The other gives an acyclic complex over the rationals. See also Miller
\cite[Corollary 4.5 and Theorem 4.11]{miller}. We give the chain argument
to make the passage between coefficient fields explicit.

Let $W$ be a nonempty finite set of Boolean variables. Identify an input with
the subset of variables that take value one. For an increasing nonconstant function $h$ write
$\mathcal K(h)=\{U\subseteq W:h(U)=0\}$. This is a simplicial complex.
Acyclicity throughout means vanishing of all reduced homology groups over
the indicated field. We use augmented chains, including the empty face in
degree $-1$.

\begin{lemma}[Orbit restrictions]\label{lem:orbit}
Suppose $h$ is increasing and $D(h)<|W|$. Let $T$ be an elementary abelian
$p$-group permuting $W$ and preserving $h$. On the set $X$ of $T$-orbits
define $a(U)=h(\bigcup_{O\in U}O)$ for $U\subseteq X$.
If $h$ is nonconstant, $\mathcal K(a)$ is acyclic over both $\F_p$ and $\Q$.
For any permutation $\pi$ of $X$ preserving $a$, with set of cycles
$\mathcal O$, one has, even for constant $h$,
\begin{equation}\label{eq:euler}
      \sum_{J\subseteq\mathcal O}(-1)^{|J|}
                  a\Bigl(\bigcup_{B\in J} B\Bigr)=0 .
\end{equation}
\end{lemma}

\begin{proof}
Assume first that $h$ is nonconstant. Its values on the empty and full sets
differ, so $a$ is nonconstant too.

\emph{The decision tree.}
The complex $\mathcal K(h)$ is acyclic over any field by induction on $|W|$.
For $|W|=1$ the depth hypothesis is impossible. Otherwise query a variable
$w$ at the root of an optimal tree. The two restrictions $h_0,h_1$ have depth less than
$|W|-1$, since we may omit repeated queries. Their rejection families
$K_0,K_1$ satisfy $K_1\subseteq K_0$. The deletion $K_0$ is acyclic by
induction or is the full simplex on the nonempty remaining set.
If $h_1$ is identically one then $\mathcal K(h)=K_0$.
Otherwise $h_1$ is nonconstant and $K_1$ is acyclic. The complex is then
the union of $K_0$ with the cone on $K_1$ from $w$, intersecting in $K_1$.
The reduced Mayer--Vietoris sequence gives the claim.

\emph{Translations and fixed faces.}
Subdivide barycentrically, so simplices are flags of nonempty faces. Any
element stabilizing a flag as a set fixes its members individually, since
their sizes differ. Here is the elementary Smith theory calculation
(cf.\ \cite[Theorem 3]{kss}). For a generator $\sigma$ of order $p$, let
$C$ be the augmented chain complex of the subdivision over $\F_p$, and
$F$ the chains of its pointwise fixed subcomplex. Put $B=1-\sigma$ and
$C_i=B^i C$. For $1\le i<p$ there is an exact sequence of complexes
\[
   0\longrightarrow F\oplus C_{p-i}
       \longrightarrow C \xrightarrow{B^i} C_i\longrightarrow 0 .
\]
Indeed orient flags by increasing size. In each degree the basis splits
into singleton orbits and free orbits of size $p$. On a free orbit the module
is $\F_p[B]/(B^p)$, where $\ker B^i=\operatorname{im} B^{p-i}$.
The singleton orbits span $F$.

Since $C$ is acyclic, the homology in degree $j$ of $C_i$ is the direct sum
of those in degree $j-1$ of $F$ and $C_{p-i}$.
Summing dimensions over all $j$ and applying the same identity with $i$
and $p-i$ interchanged shows that $F$ is acyclic. Iterate over commuting
generators of $T$, omitting any that act trivially.
A fixed flag consists of unions of $T$-orbits, so the resulting complex is
the barycentric subdivision of $\mathcal K(a)$. Subdivision preserves homology.
The ranks of integer boundary matrices can only increase on passing from
$\F_p$ to $\Q$. Exactness therefore persists over $\Q$.

\emph{The alternating sum.}
Take the alternating trace of $\pi$ on the augmented rational chains of
$\mathcal K(a)$. It is zero since traces on successive boundary spaces
cancel by exactness. A fixed face $U$ is a union of cycles indexed by $J$.
Its orientation contributes the sign $(-1)^{|U|-|J|}$, and the degree
contributes $(-1)^{|U|-1}$. Thus the sum of $(-1)^{|J|}$ over rejected
unions vanishes. The sum over all unions is zero because $X\ne\varnothing$.
Subtracting gives \eqref{eq:euler}. If $h$ is constant the formula follows
directly from the same full sum.
\end{proof}

We will apply the lemma to restrictions of a graph property $g$. Their depths
are at most $D(g)$, since a tree can supply every prescribed answer for free.
A vertex permutation preserving the prescription induces a permutation of $X$
whenever it normalizes $T$. For example, on a field of prime-power order $P$,
translations form an elementary abelian group, normalized by multiplication
by a generator of $\F_P^\times$. Together they act transitively on unordered
pairs, since a multiplier can adjust a nonzero difference and a translation
can adjust one endpoint.

\begin{corollary}[Kahn, Saks and Sturtevant {\cite[Theorem 1]{kss}}]\label{cor:kss}
Every nonconstant monotone graph property on a prime-power number of
vertices is evasive.
\end{corollary}
\begin{proof}
For an increasing property of smaller depth use translations on the full
vertex set and the induced multiplier on pair orbits. This gives one cycle
in \eqref{eq:euler}, equating the empty and complete graphs. Complementing
the output gives the decreasing case.
\end{proof}

\section{Comparing two block sizes}\label{sec:packing}

For this section assume that $g$ is increasing on $m$ vertices, rejects all graphs
with an isolated vertex and accepts all graphs with a universal vertex.
Its dual $g^*(H)=1-g(\overline H)$ satisfies the same conditions and has
the same depth, by flipping all query answers and the output
\cite[\S 2(III)]{best}. Fix a prime power $P<m$. Throughout the section assume
\begin{equation}\label{eq:threshold}
        D(g)<L_m(P),\qquad L_m(P)=\binom P2+P(m-P).
\end{equation}
This is precisely the number of pairs meeting a given $P$-set $A$.
Whenever we prescribe a graph outside $A$, we leave all these pairs free
before applying Lemma~\ref{lem:orbit}.

\begin{lemma}[Erasing edges inside a block]\label{lem:erase}
If all edges from $A$ to its exterior are absent, $g$ is zero.
If they are all present, $g$ is one.
Now split the exterior into nonempty sets $S,J$ and fix an exterior graph
with an automorphism consisting of one cycle on $S$ and one on $J$.
If $A$ has no edges to $S$ and all edges to $J$, changing any edges inside
$A$ leaves $g$ unchanged.
\end{lemma}

\begin{proof}
The two-orbit argument uses the affine action of
\cite[proof of Theorem 2.9]{thesis}. Compare the cut test in
\cite[\S 3, (4)]{dugongue} and the simultaneous multiplier and exterior
permutation in \cite[Theorem 3]{wp}. For an exterior cycle with a
coprimality hypothesis see \'Angel and Borja \cite[Proposition 4.2]{angel}.
Identify $A$ with $\F_P$. Apply translations on $A$ and then
one permutation acting by a primitive multiplier there and by the indicated
automorphism outside. The cycles on translation orbits give one part for
the internal pairs of $A$ and one cut per exterior cycle. Indeed a power of
the permutation moves the exterior endpoint to its destination, after which
a translation adjusts the other endpoint. No coprimality condition is needed.

First fix the exterior either empty or complete and use one cycle on it.
Write $h(x,y)$ for the value with internal bit $x$ on $A$ and cut bit $y$.
By \eqref{eq:euler},
\[
        h(0,0)-h(1,0)-h(0,1)+h(1,1)=0 .
\]
We have $h(0,0)=0$ and $h(1,1)=1$ by the endpoint conditions on $A$.
For an empty exterior, $h(1,0)=0$ by isolation outside, giving $h(0,1)=1$.
For a complete exterior, $h(0,1)=1$ by universality outside, giving $h(1,0)=0$.
Monotonicity extends these two conclusions to arbitrary interiors on both sides.

With the two exterior cycles in the statement, let $h(x,y,z)$ have internal
bit $x$ and cut bits $y,z$ to $S,J$, respectively. Set
$\Delta(y,z)=h(1,y,z)-h(0,y,z)\ge0$. This time \eqref{eq:euler} gives
\[
  \Delta(0,0)-\Delta(1,0)-\Delta(0,1)+\Delta(1,1)=0 .
\]
The two extreme terms vanish by the first part. Both middle terms have
the same sign, so each vanishes as well. Monotonicity fills in every choice
of internal edges.
\end{proof}

\begin{lemma}[Two erasures]\label{lem:two}
If $m=P+s+t$, with $s,t>0$ and $t\le P$, then
\[
             v_s=g(K_s\sqcup K_{P,t}).
\]
\end{lemma}
\begin{proof}
Keep a clique $S$ of size $s$ separate throughout. In the other clique of
size $P+t$, take a $P$-set $A$ and call the remaining $t$ vertices $J$.
Erase all edges inside $A$ by Lemma~\ref{lem:erase}. The exterior consists
of two cliques, so independent cycles on $S$ and $J$ preserve it.

The edges inside $J$ still need to go. Choose $J'$ of size $t$ \emph{inside
the now independent set $A$}. Call the other $P$ vertices of the component
$A'$. Make $A'$ complete and join it completely to $J'$. This only adds
edges because $J'$ was independent. Erase all edges inside $A'$ by the
same lemma, now with exterior a clique on $S$ and an independent set on
$J'$. The resulting $K_s\sqcup K_{P,t}$ has value at least $v_s$. It is a
subgraph of the original two cliques, giving equality.
\end{proof}

\begin{proposition}[Packing]\label{prop:packing}
If $m+e=P+s+s'$ with $e\in\{0,1\}$ and $2\le s,s'\le P$, then
\[
                    v_s\le u_{s'} .
\]
\end{proposition}
\begin{proof}
Choose sets $C,C'$ of sizes $s,s'$ with exactly $e$ common vertices.
The remaining set $A$ has size $P$. Form a graph $G$ from the clique on
$C$ and the complete cut between $A$ and $C'\setminus C$. Form $G'$ by
interchanging $C,C'$. These two graphs share no edges. Indeed their
cliques overlap in at most one vertex, and the two cuts use disjoint
sets of exterior endpoints. See Figure~\ref{fig:pack}.

Since $1\le s'-e,s-e\le P$, Lemma~\ref{lem:two} gives $g(G)=v_s$
and, for the dual, $g^*(G')=1-u_{s'}$. The depth hypothesis
\eqref{eq:threshold} applies to both. Now $G\subseteq\overline{G'}$, so
\[
                v_s=g(G)\le g(\overline{G'})=1-g^*(G')=u_{s'} .
                \qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.2cm,y=1cm, every node/.style={font=\small}]
\draw[inklink,fill=inklink!7,very thick,rounded corners=10pt]
 (-3.75,0.12) rectangle (0.25,1.10);
\draw[warm,fill=warm!6,thick,dashed,rounded corners=10pt,fill opacity=.60]
 (-0.25,0.12) rectangle (3.75,1.10);
\node at (0,0.61) {$w$};
\node at (-2,0.61) {$C\setminus\{w\}$};
\node at (2,0.61) {$C'\setminus\{w\}$};
\node[inklink] at (-2,1.42) {clique of $G$};
\node[warm] at (2,1.42) {clique of $G'$};
\draw[thick,rounded corners=6pt] (-1.35,-1.62) rectangle (1.35,-.96);
\node at (0,-1.29) {$A$ \quad ($P$ vertices)};
\draw[inklink,very thick] (2,.12) -- (.88,-.96);
\draw[warm,thick,dashed] (-2,.12) -- (-.88,-.96);
\node[warm,anchor=east] at (-1.8,-.69) {complete cut in $G'$};
\node[inklink,anchor=west] at (1.8,-.69) {complete cut in $G$};
\end{tikzpicture}
\caption{Packing when $e=1$. Solid blue marks the two components of $G$,
dashed brown those of $G'$. The shared vertex $w$ belongs to both
cliques and neither cut. For $e=0$ the two cliques are disjoint.}
\label{fig:pack}
\end{figure}

\section{A finite obstruction on five equal blocks}\label{sec:finite}

We next show that a complete cut with one side just below a fifth of the
vertices forces a large depth if it is accepted. We need only the condition
on isolated vertices in this step.

\begin{lemma}[Five blocks, computer-assisted]\label{lem:five}
Let $m=5q+b$ with $q$ a prime power and $0<b<q$. Suppose an increasing
graph property $g$ on $m$ vertices rejects every graph with an isolated vertex.
Then
\[
              g(K_{q,m-q})=1\quad\Longrightarrow\quad D(g)\ge10q^2 .
\]
\end{lemma}

We prove the lemma in this section and Section~\ref{sec:search}.
Assume $g(K_{q,m-q})=1$ and $D(g)<10q^2$. The aim is to represent some
values of $g$ by a table of fixed size, then show that no table satisfies
all the resulting constraints.

\subsection{The table and the exchange}

Five equal blocks give ten complete bipartite graphs, one for each pair of
blocks. The key is to compare restrictions with different neighborhoods of
the remaining vertices.

Let $I=\{0,1,2,3,4\}$ and $X=\binom I2$. Use an independent set of $q$
vertices for each label in $I$ and an independent set of $b$ vertices for
label $5$. For $U\subseteq X$ and $Y\subseteq I$, let $a_Y(U)$ be the
answer on the graph having all edges between the blocks of $i,j$ for
$ij\in U$, all edges between $5$ and the blocks in $Y$, and no other edges.
We call the pairs $5i$ spokes. The table is invariant under simultaneous
relabeling of $U,Y$ by $\Sym(I)$.

Adding any one of the fifteen label pairs cannot decrease an entry.
An isolated label forces zero. A star on the six labels centered at $i\in I$
forces one since its graph is $K_{q,m-q}$. We also have, writing
$N_U(i)=\{j:ij\in U\}$,
\begin{equation}\label{eq:exchange}
      a_Y(U)\ \le\ a_{N_U(i)}\bigl(U\cup\{ij:j\in Y\}\bigr)
                         \qquad (i\notin Y).
\end{equation}
This is the exchange of Wu and Peng \cite[\S 4(ii)]{wp3} specialized to
independent interiors. It is also an instance of the transfer rule of
Mart\'in Salvador \cite[\S 2(E)]{salvador}. Exchange all $b$ vertices of block $5$ with $b$ of the
$q$ vertices of block $i$. There were no edges between those blocks, so both
remain independent. The new block $5$ sees $N_U(i)$. The new block $i$
contains vertices of both origins, so completing its adjacencies to
$N_U(i)\cup Y$ gives exactly the graph on the right. Only edges were added.

\subsection{What the ten cuts must satisfy}

Fix $Y$. Prescribe all spokes as in its definition and all within-block
pairs absent. Leave the $10q^2$ individual pairs between distinct ordinary
blocks free. Translate independently in the five copies of $\F_q$,
fixing block $5$ pointwise. Related block actions appear in
\cite[\S 4]{cks}, \cite[Theorem 3]{wp} and \cite[\S 1]{dugongue}.
The translations form an elementary abelian group in the characteristic
of $\F_q$, with exactly ten orbits on the free pairs, indexed by $X$.

Under our depth assumption Lemma~\ref{lem:orbit} therefore gives the
Euler equations \eqref{eq:euler} for $a_Y$ and every $\pi$ induced on $X$ by
\[
                  G_Y=\Sym(Y)\times\Sym(I\setminus Y).
\]
It also gives rational acyclicity of $K_Y=\{U:a_Y(U)=0\}$ if $a_Y$ is
nonconstant. Indeed the empty and full choices of the free pairs already
determine constancy of the restriction. We next extract additional tests
from this acyclicity. For an earlier use of systems of equations on
graph indicators see Engstr\"om \cite[Theorem 14]{engstrom}.

\subsection{Signed sums of boundaries}\label{sec:signed}

A cycle in $K_Y$ must bound there. We can rule out a proposed table by
finding a cycle and a cochain which vanishes on all boundaries in $K_Y$
but pairs nontrivially with the cycle. We generate both from a single
simplex and one of its facets.

Work in the augmented rational chains of the full simplex on $X$.
Give the oriented faces $[V]$ the lexicographic order on their vertices
(the pairs in $X$), and declare this basis orthonormal. Let $\partial$
be the boundary and $\delta=\partial^\top$. Each permutation acts by
relabeling and sorting the result, with the sign of that sorting permutation.
For $G\le G_Y$ and a homomorphism $\chi:G\to\{1,-1\}$, put
\[
                        R=\sum_{\sigma\in G}\chi(\sigma)\,\sigma .
\]
This sign is in addition to the orientation sign. The action is orthogonal
and commutes with the boundary. Consequently $R$ commutes with $\partial$
and $\delta$, and $R^\top=R$, $R^2=|G|R$ by inversion and multiplication in $G$.

\begin{lemma}[A disjunction from one facet]\label{lem:signed}
For $\varnothing\ne V\subseteq X$ and a facet $H$ of $V$ having nonzero
coefficient in $z=R\partial[V]$, at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some $U\in\supp z$ satisfies $a_Y(U)=1$.
\item Some $W\in\supp(R\delta[H])$ satisfies $a_Y(W)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $c=R[H]$. Then $\partial z=0$ and
\[
       \langle c,z\rangle=|G|\langle[H],R\partial[V]\rangle\ne0 .
\]
Both supports are nonempty, since this pairing is also
$\langle\delta c,R[V]\rangle$. This proves the assertion for a constant
table at $Y$. Otherwise, if (i) fails, $z$ is a cycle in $K_Y$.
By acyclicity $z=\partial t$ for a chain $t$ in $K_Y$. If (ii) also fails,
$\delta c=R\delta[H]$ vanishes on all faces of $K_Y$. This contradicts
$\langle c,z\rangle=\langle\delta c,t\rangle$.
\end{proof}

For example, take $Y=\{0\}$, $\tau=(1\ 2)$, $R=1-\tau$ and
$V=\{01,03\}$. Then
\[
 R\partial[V]=(1-\tau)([03]-[01])=[02]-[01].
\]
The term $[03]$ has canceled. For $H=\{01\}$ we get $c=[01]-[02]$,
with pairing $-2$. In particular the two surviving faces of the cycle
are distinct even though their \emph{table entries} agree. We must compute
the supports before identifying entries under permutations.

\section{Exhausting the possible tables}\label{sec:search}

We give the complete finite test. It takes no input data. The computation
uses integer addition and comparisons, set operations and a binary recursion.
The signed tests form a sufficient collection for this contradiction. They
need not characterize acyclicity.

\subsection{Generating the constraints}

Represent $(U,Y)$ by a fifteen-bit integer. From least to most significant,
the bits are
\[
  01,\ 02,\ 03,\ 04,\ 12,\ 13,\ 14,\ 23,\ 24,\ 34,\ 05,\ 15,\ 25,\ 35,\ 45 .
\]
Let $x(U,Y)$ denote the Boolean variable indexed by the \emph{least} integer
among the $120$ relabelings fixing $5$. The following three steps specify
all rows of the test.

\begin{enumerate}
\item For every representative, insert the implications to all representatives
obtained by adding one missing pair or applying \eqref{eq:exchange} once.
Fix to zero every class with an isolated label and to one the star class
centered at an ordinary label. Propagate ones forward and zeros backward
along implications to closure. All operations commute with relabeling, so
representatives suffice.

\item For each $d=1,2,3,4$ use $Y=\{0,\ldots,d-1\}$. For each permutation
in $G_Y$, find its cycles on the ten pairs $X$. Start a row at zero. For
each subset $J$ of these cycles, add $(-1)^{|J|}$ to the coefficient of
$x(\bigcup_{B\in J} B,Y)$. Equate the resulting linear form to zero.

\item For the same four $Y$, take $G=G_Y$ and also each two-element group
generated by a single transposition in $G_Y$. For each such $G$ use
\[
  \chi(\sigma)=\sgn(\sigma|_Y)^\alpha
                \sgn(\sigma|_{I\setminus Y})^\beta,\qquad
                  \alpha,\beta\in\{0,1\}.
\]
Loop over all nonempty $V\subseteq X$. For each facet $H$ of $V$ that
lies in $Z=\supp(R\partial[V])$, put $B=\supp(R\delta[H])$ and insert the
clause
\[
       \bigvee_{U\in Z} x(U,Y)\quad\lor\quad
       \bigvee_{W\in B}\neg x(W,Y).
\]
One may take just the least $V$ in each $G$-orbit. Relabeling changes
the projected chains only by an overall sign, and carries the admissible
facets to the admissible facets.
\end{enumerate}

For clarity, the following routine computes either support in step 3.
Here $F$ is $V$ for a boundary and $H$ for a coboundary. The pairs are
ordered as above, and $\triangle$ toggles membership.
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
Initialize an integer array $t[U]=0$ for all $U\subseteq X$.\\
For $e$ in $F$ (boundary) or in $X\setminus F$ (coboundary) do\\
\> $D\gets F\triangle\{e\}$ and $i\gets|\{f\in F:f<e\}|$.\\
\> For $\sigma\in G$ do\\
\>\> $j\gets|\{(f,h)\in D^2:f<h,\ \sigma f>\sigma h\}|$.\\
\>\> $t[\sigma D]\gets t[\sigma D]+(-1)^{i+j}\chi(\sigma)$.\\
Return $\{U:t[U]\ne0\}$.
\end{tabbing}
\end{quote}
The exponent $i$ gives the face incidence sign and $j$ counts inversions
on the image of the face. The routine works also for $H=\varnothing$.

\subsection{Propagation and the result of the search}

Table~\ref{tab:counts} gives intermediate counts after step 1 and after
substitution of its fixed values into steps 2 and 3. Combine equal variables
in each equation, remove zero coefficients, and discard $0=0$. Remove
repeated literals and false constants from clauses, and discard clauses
containing a true constant or both signs of a variable. Count identical
equations and identical clauses just once. The extreme spoke counts still
enter the implications, even though we use no equations or signed tests there.

\begin{table}[ht]
\centering
\caption{Counts before propagation from the Euler equations and signed clauses.}
\label{tab:counts}
\smallskip
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$|Y|$ & Classes & Fixed 1 & Fixed 0 & Free & Equations & Signed clauses\\
\midrule
0 & 34 & 0 & 34 & 0 & 0 & 0\\
1 & 90 & 11 & 20 & 59 & 5 & 480\\
2 & 148 & 20 & 28 & 100 & 6 & 956\\
3 & 148 & 28 & 20 & 100 & 6 & 956\\
4 & 90 & 20 & 11 & 59 & 5 & 480\\
5 & 34 & 11 & 0 & 23 & 0 & 0\\
\midrule
Total & 544 & 90 & 113 & 341 & 22 & 2872\\
\bottomrule
\end{tabular}
\end{table}

There are $3595$ distinct implications from step 1 before substitution,
including self-implications. After removing self-implications and those
settled by the fixed values, $1996$ remain.

Each row bounds the total weight of its false literals by a budget.
A clause of length $k$ has unit weights and budget $k-1$. An implication
$x\Rightarrow y$ is the clause $\neg x\lor y$. Use both directions of
each equality. For $\sum_i c_i x_i\ge b$ the literal is $x_i$ if $c_i>0$
and $\neg x_i$ if $c_i<0$, with weight $|c_i|$ and budget
$\sum_{c_i>0}c_i-b$. This works because the left side equals its maximum
minus the weight of the false literals.

\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
\textsc{Count}$(A)$, for a partial assignment $A$\\
\> Repeat until $A$ stops changing\\
\>\> For each row $r$ do\\
\>\>\> $s\gets$ budget of $r$ minus the weight already false in $r$.\\
\>\>\> If $s<0$, return $0$.\\
\>\>\> Set every unset literal of $r$ of weight greater than $s$ true.\\
\>\>\> If assignments disagree, return $0$.\\
\> If $A$ is complete, return $1$.\\
\> Let $x$ be the first unset variable in increasing representative order.\\
\> Return \textsc{Count}$(A\cup\{x=1\})+$ \textsc{Count}$(A\cup\{x=0\})$.
\end{tabbing}
\end{quote}
A forced assignment is necessary because the other value would exceed a
budget. The two recursive calls partition the remaining completions, so
induction on the number of unset variables proves that this counts precisely
the solutions. For efficiency one can update only the rows containing a
newly false literal. A force persists until it is satisfied or a conflict is
found, so taking rows in any order gives the same closure or a conflict.

Starting with the fixed values in Table~\ref{tab:counts}, the first split
is at the integer $1052$. The computation makes $847\,965$ calls, of which $423\,982$ branch and $423\,983$ end in
conflict. The maximum depth, with the root at zero, is $70$. The returned
count is \textbf{zero}. The implications and fixed values follow from
monotonicity, the star and isolate conditions and \eqref{eq:exchange}.
Lemmas~\ref{lem:orbit} and~\ref{lem:signed} supply the remaining constraints.
This contradiction proves Lemma~\ref{lem:five}.

\section{Choosing the orders and proving the bound}\label{sec:end}

There are two numerical requirements. We need both small blocks to be just
below one fifth of the vertices, and the large block in the packing must
have prime-power order. We first isolate exactly what the graph argument
gives for any compatible sizes.

\begin{proposition}\label{prop:transfer}
Suppose an increasing property $g$ on $m$ vertices rejects every graph
with an isolated vertex and accepts every graph with a universal vertex.
Let $q,q',P$ be prime powers with
\[
  m/6<q,q'<m/5,\qquad P=m+e-q-q',\qquad e\in\{0,1\}.
\]
Then
\[
                D(g)\ \ge\ \min\{10q^2,10(q')^2,L_m(P)\}.
\]
\end{proposition}
\begin{proof}
Both remainders lie strictly between zero and the corresponding block size.
Also $2\le q,q'\le P<m$. If the depth were below all three quantities,
Lemma~\ref{lem:five} for $g$ at $q$ would force $u_q=0$. The same lemma
for $g^*$ at $q'$ would give $1-v_{q'}=0$. Proposition~\ref{prop:packing}
with $s=q'$ and $s'=q$ gives $v_{q'}\le u_q$, a contradiction.
\end{proof}

Representations by sums of primes have also been used to construct group
actions for sparse graph properties \cite[\S\S 4.2--4.3]{bbkn}.
Here the primes must lie in two prescribed size ranges. We use only a
fixed relative width, chosen before sending the graph order to infinity.

\begin{lemma}[Three primes]\label{lem:primes}
Fix $0<\eta<1/30$. For every sufficiently large integer $m$, let $e=0$
if $m$ is odd and $e=1$ otherwise. There are primes $q,q',P$ satisfying
\[
 (1/5-\eta)m<q,q'<m/5,\qquad P=m+e-q-q'.
\]
\end{lemma}
\begin{proof}
Write $M=m+e$, which is odd. Use Green and Tao
\cite[Corollary 1.7 and formula (1.7)]{gt} with the three forms
\[
              x,\qquad y,\qquad M-x-y
\]
on the square $[(1/5-3\eta/4)m,(1/5-\eta/4)m]^2$.
The homogeneous parts are pairwise nonparallel, with rank two and
codimension one in the target. Thus this instance of the estimate is
unconditional. In their notation we may take $(N,d,t,L)=(M,2,3,5)$, since the norm
in (1.1) divides the constant term $M$ by the scale. The square
lies in $[-M,M]^2$ and all three forms are positive there. Consequently
the sum of the product of their von Mangoldt weights over its integer points
equals the area times the product of the local factors, up to $o(M^2)$.

At a prime $\ell$, the local factor is the fraction of pairs modulo $\ell$
where all three forms are nonzero, divided by $(1-1/\ell)^3$. Of the
$(\ell-1)^2$ pairs with both coordinates nonzero we exclude $\ell-1$
if $\ell\mid M$ and $\ell-2$ otherwise. The factor is therefore
\[
 \begin{cases}
  1-1/(\ell-1)^2 & \ell\mid M,\\
  1+1/(\ell-1)^3 & \ell\nmid M .
 \end{cases}
\]
It is $2$ at $\ell=2$. Over odd primes the product is uniformly bounded
below by the positive product of the smaller factors. The weighted count
is thus $\Omega_\eta(M^2)$. There are $O(\sqrt M\log M)$ proper prime
powers up to $M$, each fixing any one form on a line with $O(M)$ possible
points. Their total contribution is $O(M^{3/2}\log^4 M)$, since each weight
is at most $\log M$. A triple of primes remains.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume $f$ increasing, complementing the output if necessary. Let $p_0$
be the largest prime at most $n$. By the prime number theorem $p_0=n-o(n)$.
Use the isolated and universal vertex reduction of Rivest and Vuillemin
\cite[Lemma 4.7]{rv}, as in \cite[proof of Theorem 2.9]{thesis}.
While more than $p_0$ vertices remain, fix one vertex to be isolated or
universal in the remaining graph if either choice leaves a nonconstant
property. Each step preserves invariance on the remaining vertices and
cannot increase depth.

If we reach $p_0$, Corollary~\ref{cor:kss} gives $D(f)\ge\binom{p_0}2$.
Otherwise we stop at some $m>p_0$ with an increasing nonconstant property
$g$. Both prescriptions now give constants. Since the isolated prescription
includes the empty graph and the universal one includes the complete graph,
these constants are zero and one respectively. Invariance gives the two
endpoint conditions for every vertex.

For fixed $\eta$ as in Lemma~\ref{lem:primes}, take the three primes
supplied there. The hypotheses of Proposition~\ref{prop:transfer} hold
because $1/5-\eta>1/6$. We have $P\ge3m/5$, so
\[
 L_m(P)=\binom m2-\binom{m-P}2\ge\frac{21}{50}m^2-\frac m2 .
\]
Consequently
\[
 D(f)\ge D(g)\ge
 \min\left\{10(1/5-\eta)^2m^2,\ \frac{21}{50}m^2-\frac m2\right\}.
\]
Since $p_0\le m\le n$, the lower limit of $D(f)/n^2$, even taking the
minimum over all eligible $f$ at each order, is at least $10(1/5-\eta)^2$.
Letting $\eta$ decrease to zero gives $2/5$, as required.
\end{proof}

The limiting step is the obstruction on the ten cuts. To see the next
question concretely, replace five equal blocks by six. A corresponding
implication from acceptance of $K_{q,m-q}$ to depth at least $15q^2$ for
$m=6q+b$ and $0<b<q$ would give a fraction $5/6$ asymptotically.
Indeed the prime argument works with $1/6$ in place of $1/5$ and
$0<\eta<1/42$, while $P\ge2m/3$ gives $L_m(P)\ge4m^2/9-m/2$.
The six-block implication and full evasiveness remain open here.

\phantomsection
\addcontentsline{toc}{section}{References}
\raggedright
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}